\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{HTML}{113E57}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={The Cost of Sharing in Circuits for the Minimum Circuit Size Problem},pdfauthor={Yan Ru Pei},pdfkeywords={Minimum Circuit Size Problem, circuit lower bounds, formula size, gate sharing, mutual information}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\color{ink}The Cost of Sharing in Circuits\\for the Minimum Circuit Size Problem}
\author{Yan Ru Pei\\[3pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026\\[3pt]\small\strut\href{https://doi.org/10.5281/zenodo.25695038}{https://doi.org/10.5281/zenodo.25695038}}
\begin{document}
\maketitle
\begin{abstract}
Let $N=2^n$, $s=n^a$ for a fixed integer $a\ge2$, and $L=s\log_2 s$.
Consider a binary De Morgan circuit with free negations deciding whether
an $N$-bit truth table has circuit size at most $s$. If $R$ distinct
internal gates have fanout at least two and $W$ operand positions read
raw inputs, then $(R+1)\max\{1,W/N\}^2=\Omega(L)$. In particular at
$s=n^2$ and $R\le n^2$ the size is $\Omega(N\sqrt{\log n})$.
The proof combines a distribution on small truth tables with a conditional
sensitivity estimate for formulas. For $d=\max\{1,W/N\}$ with $d^2\le\kappa L$ and a small absolute
$\kappa>0$, a sample of predictions of reused gate values conveys
$\Omega(L/d^3)$ bits about sampled inputs under a specified distribution
of positives, even given the hashing data and other observed bits.
The estimate permits limited errors and erasures.
\end{abstract}

\section{Introduction}
A circuit can send one computed bit to many places at no additional
gate cost. How much does this help when deciding whether a truth table
has a small circuit? We measure sharing by the number of distinct gates
used more than once. A single such gate may supply arbitrarily many
operands. Our main bound relates this number to the total number of
raw input occurrences. It applies even when the graph has no depth
bound and the shared values depend on one another.

We work in the almost-formula model of Chen, Hirahara, Oliveira, Pich,
Rajgopal and Santhanam~\cite[Sections 3.3 and 5.1.3]{choprs}.
The decomposition into principal formulas and the use of guessed values
and consistency checks at shared gates come from their work. Our
question concerns exact decision at a prescribed polynomial threshold.
For comparison, the Lean development accompanying Thistlethwaite~\cite{thist}
contains a transfer in \texttt{CandidateAFromTal.lean} with a shrinkage
hypothesis in the spirit of Tal~\cite{tal}. That transfer concerns a seed
gap with upper threshold $2^{\lfloor\sqrt n\rfloor}$, lower threshold
$\lfloor 2^{\lfloor\sqrt n\rfloor}/(10n)\rfloor$ and at most $n^2$
shared gates. Our exact polynomial thresholds eventually lie below
that interval.

The proof of Theorem~\ref{thm:sharing} exploits the scarcity of accepted
words twice. First, if many bits could change without affecting any of
the local formulas, a large subset could change simultaneously. Second,
we choose an accepted input whose distribution is close to uniform on
small coordinate sets. Once the shared values are guessed, a formula
can detect only a limited number of flips on such inputs. To control
all guesses at once we prove a sensitivity estimate conditional on an
arbitrary event. The logarithmic cost of conditioning leads to a
quadratic tradeoff.

Theorem~\ref{thm:info} replaces the count of guesses with a local
information bound. We sample some of the formulas and observe
predictions only at their incident shared gates. The proof rewards
sensitivity and penalizes inconsistent predictions. This still gives
a constraint when there are far more shared gates than the first
bound requires. We make no assumption that information in different
samples adds.
\section{Exact decision circuits and sharing}

Fix an integer $a\ge 2$ and put
\[
 N=2^n,\qquad s=n^a,\qquad L=s\log_2 s .
\]
A coordinate of $x\in\{0,1\}^N$ is an address in $\{0,1\}^n$. Let
$\mathcal Y$ be the set of tables $x$ for which the function taking an
address to its entry in $x$ has a circuit of size at most $s$. These
inner circuits have binary AND and OR gates, unary NOT gates, free
inputs and unrestricted fanout. Either convention for charging the
constant gates is allowed. An exact decision circuit accepts precisely
$\mathcal Y$. The outer circuit uses binary AND and OR with free negations, constants and unrestricted fanout. We trim unused
gates, propagate constants and represent negations by signs on wires
and on the output.

Write $W$ for the number of operand positions occupied by raw table
bits, and put $d=\max\{1,W/N\}$. For a binary gate $g$ let $f_g$ be
its number of uses as an operand. Both counts include repeated
positions, regardless of signs. Write $\mathcal R$ for the set of
gates with $f_g\ge 2$ and $R=|\mathcal R|$. We call these gates
\emph{reused}. All asymptotics below are as $n\to\infty$ for fixed
$a$. Constants in the lower bounds are absolute.

\begin{theorem}\label{thm:sharing}
Every exact decision circuit satisfies
\[
                 (R+1)d^2=\Omega(L).
\]
\end{theorem}

Since a circuit with $G$ binary gates has $W\le 2G$ and $W\ge N-O(L)$ below,
this gives $G=\Omega(N\sqrt{L/(R+1)})$. In particular, a circuit with $R=o(L)$ requires superlinear size in
$N$. The proof will sample small formulas from the circuit. There are
at most $2^R$ ways to set the reused values in all the sampled
formulas together. We control the best choice among them by an
exponential moment estimate for formula sensitivity.

\section{A distribution on accepted tables}

Write $H=|\mathcal Y|$. Describing each gate by its type and its
operands, and specifying the output, gives
$\log_2 H=O(s\log_2(n+s))=O(L)$. Both constant tables are accepted.
Consequently, for large $n$ the decision function is nonconstant and
cannot be a literal. The unused coordinates may vary freely on any
accepted input, so
\begin{equation}\label{eq:share-occ}
                         W\ge N-\log_2 H .
\end{equation}

The aim is uniformity on each fixed set of addresses with high
probability over the choice of a family, as in Pagh and Pagh~\cite[Theorem 1.1]{pagh}.
We use the unique-neighbor criterion of Siegel, as in
Thorup~\cite[Lemma 2]{thorup}, and count all gates of the inner circuit.

\begin{lemma}\label{lem:share-law}
There are an absolute constant $c>0$ and jointly distributed random
variables $(D,X)$ with $X\in\mathcal Y$ such that the following holds
for every fixed set $Q$ of at most $cL$ coordinates. Except on an
event determined by $D$ of probability at most
\[
           \eta=O_c(L^{-3/5}\log L+L^{-1})=o(L^{-1/2}),
\]
the conditional law of $X_Q$ given $D$ is uniform on $\{0,1\}^Q$.
The exceptional event may depend on $Q$.
\end{lemma}

\begin{proof}
Choose a uniform affine map over $\mathbb F_2$ from the address space
to $k=\lceil 4\log_2 L\rceil$ bits. In each of several independent
rounds, hash the projected address into $M$ buckets, where $M$ is a
power of two specified below. The bits of the hash are independent
uniform multilinear polynomials of degree at most three in the $k$
bits. Each round has its own table of $M$ independent fair bits, one
per bucket. The entry of $X$ is the parity of the bits looked up in
all rounds. Let $D$ consist of the projection and all the hashes. The
table bits are independent of $D$ and of one another.

The projection is injective on $Q$ except with probability
$\binom{|Q|}{2}2^{-k}$ or less. Condition on such an injection. For
any list of at most four distinct projected addresses, the bucket
indices in a fresh round are independent and uniform. Indeed, each
address can be isolated on the list by a product of at most three
literals, one distinguishing it from each competitor. Multilinearizing
these products shows that the linear evaluation map for a hash bit
is onto.

For analysis, start with $Q$ and in each round discard any remaining
address alone in its bucket among those still present. If all
addresses are eventually discarded, the lookup parities are linearly
independent as forms in the table bits. In a proposed nonempty
dependence, consider the first round discarding an address of its
support. The corresponding table bit occurs exactly once in the sum.
This proves conditional uniformity whenever the process empties $Q$.

Start with $q=\lfloor cL\rfloor$. While $q>L^{3/5}$, use the
smallest power of two $M\ge 32q$ for one round, then replace $q$ by
$\lceil q/4\rceil$. Given a history with at most $q$ addresses before
the round, the number of colliding pairs has mean at most $q/64$.
The pair indicators are pairwise independent, including for pairs
sharing one address, so the variance is at most the mean. Each
survivor belongs to a colliding pair. By Chebyshev's inequality the
probability of more than $q/8$ pairs, hence an upper bound on the
probability of more than $q/4$ survivors, is $O(1/q)$. The total
probability of violating any of these successive bounds is
$O(L^{-3/5}\log L)$.

Finish with four rounds each using the smallest power of two
$M\ge cL$. Starting with at most $L^{3/5}$ survivors, each remaining
address has conditional probability at most $L^{3/5}/M$ of surviving
each fresh round. The expected final number is $O_c(L^{-1})$.
Together with the projection error this gives the asserted $\eta$.

We verify the inner size bound for every realization. The projection,
hashes and final parity cost $O(n\log L+\log^5 L)=o(s)$ gates by
computing monomials and using constant-size circuits for two-bit
parity. There are $O(\log L)$ rounds, with $O(\log L)$ hash bits per
round. The bucket counts sum to $O(cL)$ by geometric decrease and
$\log_2 M=\Omega(\log_2 L)$ for all rounds when $n$ is large.

Following Lupanov~\cite{lupanov}, arrange each table in rows of $C$ columns, where $C$
is a power of two between $(\log_2 M)^2$ and $2(\log_2 M)^2$.
Decode the row and column indices into indicators in $O(M/C+C)$
gates by extending all binary prefixes one bit at a time. Group the
column indicators in blocks of $\lfloor(\log_2 M)/2\rfloor$, allowing
a shorter last block. For each block precompute all subset disjunctions
by adjoining one indicator at a time to the previously computed
subsets. This costs $O(C\sqrt M)$ gates in total. For each row take
the disjunction of the precomputed choices for its one entries, mask
by the row indicator and combine the masked outputs. This costs
$O((M/C)(C/\log_2 M+1))$ gates. Thus the table costs
$O(M/\log_2 M)$ gates, and all tables together cost $O(cs)$ with an
absolute implied constant. Choosing $c$ sufficiently small completes
the proof.
\end{proof}

\section{Decomposition and detection}

Following the principal-formula construction of
Chen et al.~\cite[Section 3.3]{choprs}, cut each reused gate at all its uses, keeping its definition as a
root and representing its uses by signed external leaves. This gives
$R+1$ formula trees, including the tree at the output. For an integer
$t\ge 2$ traverse each tree from the leaves upwards, counting raw
occurrences. Whenever the count at a nonroot gate reaches or exceeds
$t$, cut there and pass count zero to the parent. Each additional
cut accounts for at least $t$ disjoint occurrences, so the number
$B$ of additional cuts is at most $W/t$. Each resulting tree has
at most $2t$ raw occurrences by the binary fan-in bound. Each new
cut supplies one external leaf. Trees with no raw occurrences still
participate in the evaluation.

At an accepted input we may substitute the actual bits of any subset
of reused gates at their uses, keeping signs. Leave the other reused
leaves and all additional cut leaves external. A tree with no external
leaves is a \emph{closed piece}. In a tree with $j\ge 1$ external
leaves consider the union of their paths to its root. Separate out
the binary branching vertices of this union. Each path segment
between branchings, or ending at a leaf or the root, together with
its attached subtrees, gives an \emph{open piece} with one incoming
bit. This bit is either an external value or the output of a branching
vertex. There are at most $2j-1$ segments, since contracting unary
paths gives $j-1$ branching vertices and at most one segment above
the last branching. Segments with no raw occurrences need no test.
Every raw occurrence belongs to exactly one piece.

Call a coordinate \emph{detected} at $x$ if flipping it, at all its
occurrences, changes the output of some piece for some setting of
the incoming bit, with all substitutions held fixed. Closed pieces
are tested at their unique evaluation.

\begin{lemma}\label{lem:share-detect}
At every $x\in\mathcal Y$, with any subset of reused values correctly
substituted, the number $z$ of undetected coordinates satisfies
\[
                    z^2\le (N+2tW)\log_2 H .
\]
In particular $z=o(N)$ uniformly when $t=O(L)$ and $d=O(\sqrt L)$.
\end{lemma}

\begin{proof}
Join two undetected coordinates if they occur in a common piece. The
number of edges is at most $\sum_m m^2/2\le tW$, summing over pieces
with their raw occurrence counts $m$. Flipping any subset of an
independent set preserves every piece as a function of its incoming
bit, since each piece sees at most one distinct flipped coordinate.
Composition through the branching vertices and induction in circuit
order now preserve all cut values and the decision. In particular
every substituted value remains correct. An independent set of size
$h$ thus gives $2^h$ accepted inputs. On the other hand, the vertices
preceding all their neighbors in a random order form an independent
set of expected size
$\sum_v(1+\deg v)^{-1}\ge z^2/(z+2tW)$ by Cauchy--Schwarz.
The bound follows since $z\le N$. In the stated range,
$(N+2tW)L=O(NL^{5/2})=o(N^2)$.
\end{proof}

\section{Sensitivity estimates for formulas}

For a Boolean function $F$ write $\sigma_F(x)$ for the number of
distinct coordinates $i$ with $F(x)\ne F(x^i)$, where $x^i$ denotes
$x$ with bit $i$ flipped. All uniform expectations in this section
are on the free coordinates after any fixed restriction. A formula
may repeat variables. We first record the constant in the mean bound
used later for local information.

We recall the rectangle proof of the Khrapchenko bound
\cite[Theorem 6.27]{jukna} in its uniform sensitivity form.
\begin{lemma}\label{lem:share-mean}
For a De Morgan formula with $m$ variable occurrences,
$\mathbb E\sigma_F\le\sqrt m$.
\end{lemma}

\begin{proof}
Push signs to the leaves. Partition $F^{-1}(0)\times F^{-1}(1)$ by
descending on each pair of inputs. At AND the zero input selects its
first false child, and at OR the one input selects its first true
child. The current node keeps values zero and one respectively.
Each choice restricts one side of a Cartesian product, so the pairs
ending at a given leaf form a rectangle $A\times B$. Only literal
leaves can be reached. Adjacent pairs in that rectangle differ at the
literal's coordinate, hence form a matching of size at most
$\sqrt{|A||B|}$. By Cauchy--Schwarz their total over all leaves is at
most $\sqrt{m|F^{-1}(0)||F^{-1}(1)|}$. Count both orientations and
divide by the cube size to obtain the claim.
\end{proof}

\subsection{A bounded low-degree approximation}

We include a proof of the known square-root approximation bound.
The scaled flow and potential induction appears in Seth's formalization
\cite{seth}. We use the two reflections and the average over powers from
Reichardt~\cite[Section 2]{reich}, with a telescoping estimate for the
particular constants needed here.
\begin{lemma}\label{lem:share-poly}
For $m\ge 1$ a formula with at most $m$ variable occurrences has a
real polynomial $P$ of degree at most $21\sqrt m$ with $|P|\le 1$
on the cube, $P\ge 4/5$ where $F=1$, and $|P|\le 1/5$ where $F=0$.
\end{lemma}

\begin{proof}
Push signs to leaves and simplify constants. A constant formula is
immediate, so take $m$ to be the remaining positive occurrence count.
Build a graph with two terminals, using one directed edge per literal
occurrence. Join disjoint child graphs in series at AND and in
parallel at OR, identifying the appropriate terminals. Write $\tau$
for the source unit vector minus the sink unit vector. Give each edge
a positive scale and let $v_e$ be its scaled tail vector minus its
scaled head vector.

We choose scales, independent of the input, satisfying two bounds.
On a true input, $\tau$ is a combination of true-edge columns with
squared coefficient norm at most $\sqrt m$. On a false input, a
vertex potential $\phi$ has terminal values $1,0$, zero drop on all
true edges and $\sum_e\langle\phi,v_e\rangle^2\le\sqrt m$.
Unit scale works at a leaf. Multiplying scales by $\lambda$ divides
the squared coefficient cost by $\lambda^2$ and multiplies the
potential cost by $\lambda^2$.

At AND multiply the scales of child $i$ of size $m_i$ by
$(m/m_i)^{1/4}$. For a true input add the two combinations, at cost
at most $\sum_i m_i/\sqrt m=\sqrt m$. On a false input extend a
false child's potential constantly through the other child, at cost
at most $\sqrt m$. At OR use $(m_i/m)^{1/4}$ instead. Any true
child supplies a combination of cost at most $\sqrt m$, and two
false potentials agree on the terminals and have combined cost at
most $\sum_i m_i/\sqrt m$. This proves the two bounds by induction.

Set $\alpha^2=9\sqrt m$ and form the matrix
$A=[\,\tau/\alpha\mid v_1\mid\cdots\mid v_m\,]$. In its column-index
space let $\Lambda$ be orthogonal projection onto $\ker A$ and $\Pi$
coordinate projection onto the first coordinate $e_0$ and the
coordinates of true literals. Put
\[
 U=(2\Pi-I)(2\Lambda-I),\qquad T=\lceil20\sqrt m\rceil,\qquad
 P=\left\langle e_0,\frac1T\sum_{j=0}^{T-1}U^j e_0\right\rangle .
\]
The entries of $U$ are affine in the bits and $U$ is orthogonal on
the cube, giving the degree and norm bounds. For true inputs, if
$\beta$ is the true-edge combination extended by zeros, then
$(1,-\beta/\alpha)$ lies in both projection ranges and is fixed by
$U$. Its squared norm is at most $10/9$. Thus $e_0$ projects onto
the fixed space with squared norm at least $9/10$, and the orthogonal
complement contributes at least $-1/10$ to $P$.

On a false input set $w=\alpha A^{\mathsf T}\phi$. Then
$\Lambda w=0$, $\Pi w=e_0$ and $\|w\|^2\le 1+9m$. Consequently
$(I-U)w=2e_0$. The averaged vector telescopes to
$(w-U^{T}w)/(2T)$, where $U^{T}$ denotes the $T$th power. Its norm
is at most $\|w\|/T\le 1/5$.
\end{proof}

\subsection{Conditioning on rare events}

For comparison, Domelevo et al.~\cite[Theorem 1.3]{cube} study
dimension-free inequalities for low-degree functions using different
input and output norms. Here we need explicit logarithmic dependence
on the inverse probability of an event.

For a real function $b$ on the cube define
$\Delta b(x)=\tfrac12\sum_i(b(x)-b(x^i))$.
\begin{lemma}\label{lem:share-derivative}
Suppose $|b|\le 1$ and $b$ has cube degree at most the integer
$D_0\ge 1$. For any weight $|w|\le 1$ and event $A$ of uniform
probability $\rho>0$,
\[
   |\mathbb E[w\Delta b\mid A]|
     \le C D_0(1+\ln(1/\rho))
\]
for an absolute constant $C$.
\end{lemma}
\begin{proof}
Write $q=1+\ln(1/\rho)$, $k=\min\{D_0,\lceil q\rceil\}$ and
$r=k/(10D_0)$. Let $T_{1-y}$ average a function after independently
resampling each bit with probability $y$. Then
$h(y)=\mathbb E[w T_{1-y}b\mid A]$ is bounded by one in absolute
value on $[0,r]$. The sign characters
$\chi_S(x)=(-1)^{\sum_{i\in S}x_i}$ form an orthonormal basis by
independence. They have multipliers $(1-y)^{|S|}$ for $T_{1-y}$ and
$|S|$ for $\Delta$. Thus $h'(0)=-\mathbb E[w\Delta b\mid A]$.

The coefficient of $y^\ell$ in $h$ has magnitude at most
$\rho^{-1/2}\binom{D_0}{\ell}$. Indeed the coefficient operator has
multipliers $(-1)^\ell\binom{|S|}{\ell}$ on the degrees $|S|\le D_0$
present in $b$. Apply Cauchy--Schwarz with
$\|b\|_2\le 1$ and $\|w\mathbf 1_A/\rho\|_2\le\rho^{-1/2}$.
Truncate $h$ at degree $k$. If $k<D_0$, the discarded part on
$[0,r]$ is bounded by
\[
 e^{k/2}\sum_{\ell>k}\left(\frac{ek}{10\ell}\right)^\ell
 \le e^{k/2}\frac{(e/10)^{k+1}}{1-e/10}\le 1 ,
\]
using $\ell!\ge(\ell/e)^\ell$. Otherwise the truncation is exact.

A degree at most $k$ polynomial on $[-1,1]$ has derivative at $1$
of magnitude at most $k^2$ times its supremum norm. To see this,
interpolate at $x_j=\cos(j\pi/k)$ for $0\le j\le k$. The derivatives
at $1$ of the Lagrange basis polynomials have signs $(-1)^j$ by
their product formula. Their absolute values therefore sum to the
derivative at $1$ of the polynomial interpolating $(-1)^j$. This
polynomial is $\cos(k\arccos x)$ by the cosine recurrence, and its
derivative at $1$ is $k^2$ by taking the limit there. Mapping $1$
to $0$ and $-1$ to $r$, the truncation has norm at most two on
$[0,r]$ and unchanged derivative at zero. Hence
$|h'(0)|\le 4k^2/r=O(D_0q)$.
\end{proof}

\begin{lemma}\label{lem:share-exp}
Consider a piece with at most $2t$ raw occurrences. Pin any subset
of its bits and draw the others independently and uniformly. Let $Y$
count distinct free coordinates detected in the piece, allowing
either incoming setting when open. For an absolute $K_0$,
\[
                   \mathbb E\exp(Y/(K_0\sqrt t))\le 2 .
\]
\end{lemma}
\begin{proof}
Fix an incoming setting if needed. Each sensitive flip changes the
polynomial of Lemma~\ref{lem:share-poly} by at least $3/5$. Thus
\[
 \tfrac9{25}\sigma_F(x)
 \le \sum_i(P(x)-P(x^i))^2
 =4P(x)\Delta P(x)-2\Delta(P^2)(x).
\]
Apply Lemma~\ref{lem:share-derivative} with $(w,b)=(P,P)$ and
$(1,P^2)$, both of degree in $b$ at most $\lceil42\sqrt{2t}\rceil$.
Summing the bounds for the two settings when open gives
$\mathbb E[Y\mid A]\le C_1\sqrt t(1+\ln(1/\rho))$.
The choice $A=\{Y\ge v\}$ yields
$\Pr(Y\ge v)\le\exp(1-v/(C_1\sqrt t))$.
Integrating this bound against the derivative of
$\exp(v/(K_0\sqrt t))$ on $[0,\infty)$ bounds the moment by
$1+eC_1/(K_0-C_1)\le 2$ for $K_0\ge(1+e)C_1$.
\end{proof}

\section{Sampling pieces}

\begin{proof}[Proof of Theorem~\ref{thm:sharing}]
Choose a large absolute $A$ and take $t=\lceil A d^2\rceil$.
It suffices to treat $R\le L$ and $d^2\le\varepsilon L$ for a small
absolute $\varepsilon$ chosen after $A$. Substitute all reused values,
using a formal string $r\in\{0,1\}^R$ for them. Only the $B$ additional
cut leaves are external. The number $M$ of pieces containing raw
occurrences satisfies
\[
 \frac W{2t}\le M\le R+1+B+2B\le 4W/t
\]
for large $n$, by \eqref{eq:share-occ} and $t=O(L)$. Piece boundaries
are fixed independently of the bit substitutions.

Call a coordinate light if it occurs at most $8d$ times in the
circuit. At most $N/8$ coordinates are excluded. Let $Y_i(x,r)$
count the distinct light coordinates detected by piece $i$. With
$r(x)$ the actual reused values on an accepted input,
Lemma~\ref{lem:share-detect} gives
$\sum_i Y_i(x,r(x))\ge N/2$.

Independently of $X$ draw $u=\lfloor cL/(2t)\rfloor$ indices
$i_1,\ldots,i_u$ uniformly with replacement from the $M$ pieces.
Choose $\varepsilon$ small enough that $u\ge cL/(4t)$. For every
accepted $x$ the expected sum at $r(x)$ is at least
$uN/(2M)\ge ut/(8d)$. Let $\mathcal B$ be the event that no two
sampled positions share a light coordinate. Given any one index,
the probability of overlap with a fresh draw is at most $16td/M$.
Thus even conditional on any one sampled index,
\[
 \Pr(\mathcal B^c\mid i_j)\le O(u^2td/M)=O(L^2/N)=o(1),
\]
using $d/W=O(1/N)$ from \eqref{eq:share-occ}. Apply this uniform
bound separately to each nonnegative summand at $r(x)$. Multiplying
the sum by $\mathbf 1_{\mathcal B}$ preserves at least a $1-o(1)$
fraction of its expectation. Averaging over $X$ and maximizing over
$r$ therefore gives
\[
 \mathbb E\left[\mathbf 1_{\mathcal B}
     \max_r\sum_{j=1}^u Y_{i_j}(X,r)\right]
       \ge (1-o(1))ut/(8d).
\]

Fix a sample in $\mathcal B$. First give its raw union independent
fair bits and condition on all nonlight bits. For any fixed $r$ the
summands are independent because their light coordinates are
disjoint. By Lemma~\ref{lem:share-exp} the exponential moment of the
sum at parameter $1/(K_0\sqrt t)$ is at most $2^u$. Bound the
exponential of the maximum by the sum of exponentials over all
strings, then apply Jensen's inequality. The expected maximum is at
most $K_0\sqrt t(R+u)\ln 2$. This bound survives averaging over the
nonlight bits. The whole union has at most $2tu\le cL$ coordinates,
so Lemma~\ref{lem:share-law} adds at most $2tu\eta=o(ut/d)$ to this
upper bound under the accepted law.

Comparing expectations and dividing by $\sqrt t$ gives
$(1-o(1))u\sqrt t/(8d)\le K_0(R+u)\ln 2$.
Since $\sqrt t/d\ge\sqrt A$, a sufficiently large $A$ forces
$R=\Omega(u)$. Now $u=\Omega(L/d^2)$, completing the proof.
\end{proof}

\section{Local information with erasures and errors}

We use the same $(D,X)$ as in Lemma~\ref{lem:share-law}. Entropies
and mutual information are in bits. Fix a set $P$ of at most $cL/2$
coordinates. For each reused gate $g$, let $Z_g\in\{0,1,?\}$ predict
its value on $X$ before edge signs, with $?$ denoting an erasure.
The vector $Z$ may be randomized given $(D,X)$. Define
\[
 E=\sum_{g:Z_g=?}(f_g+1),\qquad
 F=\sum_{g:Z_g\ne ?,\,Z_g\ne g(X)}(f_g+1).
\]
The extra unit counts the gate's own defining tree.

\begin{theorem}\label{thm:info}
There are absolute $\kappa,\delta,b>0$ such that if
\[
 d^2\le\kappa L,\qquad \mathbb E E\le\delta N/d,\qquad
 \mathbb E F\le\delta N/d^2 ,
\]
the following holds. There is a random selection $J$ of subdivided
trees, independent of $(D,X,Z)$, with distribution determined by
the circuit and $P$. Let $I(J)$ list once each reused gate incident
to these trees as a root or operand. There are disjoint sets $U,V$
of raw coordinates outside $P$, determined by $J$, such that
\[
 |U|+|V|\le cL/2,\qquad
 \Pr(g\in I(J))\le\min\{1,p(f_g+1)\},\qquad p=\frac{cL}{32W},
\]
and
\begin{equation}\label{eq:share-info}
 I(Z_{I(J)}\,;X_U\mid J,D,X_P,X_V)\ge b L/d^3 .
\end{equation}
In particular $H(Z\mid D,X_P)\ge bL/d^3$.
\end{theorem}

\begin{proof}
Take $t=\lceil Kd^2\rceil$ for a large absolute $K$, and choose
$\kappa$ small enough that $2t\le cL/8$. Use the subdivision above
and index the trees with positive raw counts by $i$, writing
$1\le m_i\le 2t$ for those counts. Thus $\sum_i m_i=W$. Keep all
cuts, including those at trees with no raw occurrences. Here light
coordinates are those outside $P$ having at most $8d$ occurrences.

\paragraph{Tests on one tree.}
Substitute incident bit predictions at reused leaves, leaving erased
leaves and additional cut leaves external. Split trees with external
leaves into open pieces as before. These are unchecked. A tree
without external leaves is closed. If its root is a reused gate with
a bit prediction, check that its computed output equals the prediction.
At a closed decision tree check that the signed decision is acceptance.
All other closed pieces are unchecked, including trees rooted at
additional cuts.

Let $a_i$ be the sum of $\sqrt m$ over unchecked pieces of tree $i$,
where $m$ is the piece's raw count. There are at most $2(B+E)$ open
pieces and at most $B+E$ unchecked closed pieces by counting external
leaves and unchecked roots. Cauchy--Schwarz gives
\begin{equation}\label{eq:share-unchecked}
                 \sum_i a_i\le\sqrt{3W(B+E)} .
\end{equation}
Let $Y_i$ sum, over pieces of tree $i$, their numbers of distinct
detected light coordinates. Thus $0\le Y_i\le m_i$. Set
\[
 T_i=\begin{cases}
 -3m_i/(4t)&\text{if the check fails},\\
 Y_i/(4t)&\text{otherwise}.
 \end{cases}
\]
For any fixed incident predictions, with nonlight bits pinned and
light bits independent and uniform, we claim
\begin{equation}\label{eq:share-score}
                  \mathbb E\exp(T_i-a_i/t)\le 1 .
\end{equation}
For an unchecked tree, Lemma~\ref{lem:share-mean} applied for each
incoming setting gives $\mathbb E Y_i\le 2a_i$. Use
$e^v\le 1+2v$ on $[0,1/2]$ and $1+a_i/t\le e^{a_i/t}$.

A checked tree consists of one closed piece and $a_i=0$. Write $q$
for its failure probability. For each light coordinate, flipping it
injects the passing inputs sensitive there into the failures. Hence
$\mathbb E[\mathbf 1_{\mathrm{pass}}Y_i]\le m_i q$.
With $v=m_i/(4t)\le 1/2$, the gain $e^{T_i}-1$ on a pass is at most
$(Y_i/m_i)(e^v-1)$ by convexity. Its expected positive contribution
is at most $q(e^v-1)$, covered by the failure loss $q(1-e^{-3v})$.
Indeed $e^v+e^{-3v}\le 2$ by convexity and the two endpoints of
$[0,1/2]$. This proves \eqref{eq:share-score}.

\paragraph{Sampling trees.}
Sample each indexed tree independently with probability $p$. Discard
the whole sample if its raw count exceeds $cL/2$. Remove any sampled
tree sharing a light coordinate with another sampled tree. Let $J$
be the retained trees, $U$ their light coordinates and $V$ all their
other raw coordinates outside $P$. Conditional on sampling $i$, the
other trees have expected sampled count of raw occurrences at most
$pW=cL/32$. Since $m_i\le cL/8$, Markov's inequality bounds the
overflow probability by $1/12$. The conditional probability of a light
overlap involving $i$ is at most $16tdp=o(1)$ by
\eqref{eq:share-occ}. Each tree is therefore retained with probability
between $p/2$ and $p$. A reused gate is incident to at most $f_g+1$
trees, giving the asserted inclusion bound.

\paragraph{The score under the accepted law.}
For a realized $X,Z$, temporarily correct the erroneous predictions
while keeping all erasures. Every check then passes. By
Lemma~\ref{lem:share-detect}, at least $N/2$ light coordinates are
detected, since $|P|=o(N)$ and at most $N/8$ coordinates have
multiplicity above $8d$. Restoring the errors affects at most $F$
trees. The unaffected trees retain at least $N/2-2tF$ total
detections, and each affected score is at least $-3/2$.

Let $G$ be the good event of Lemma~\ref{lem:share-law} for
$P\cup U\cup V$. It depends only on $D,J$ and
$\Pr(G^c\mid J)\le\eta$. Define
\[
              S=\mathbf 1_G\sum_{i\in J}(T_i-a_i/t).
\]
Discarding $G^c$ loses at most $\eta pW/(4t)=o(pN/t)$ in expectation,
since the sum is bounded above by $\sum_{i\in J}m_i/(4t)$ and
$\eta d=o(1)$. This estimate allows the errors and erasures to be
correlated with $D$. Using independence of the sampling before this
discard, the retention bounds, \eqref{eq:share-unchecked} and
concavity of the square root give
\[
 \mathbb E S\ge
 \frac{p}{8t}(N/2-2t\mathbb E F)
 -\frac{3p}{2}\mathbb E F
 -\frac p t\sqrt{3W(B+\mathbb E E)}-o(pN/t).
\]
After division by $pN/t$ the right side is at least
\[
 \frac1{16}-\frac74(K+1)\delta-\sqrt{3(1/K+\delta)}-o(1)
\]
by $B\le W/t$ and $W\le dN$. Choose $K$ sufficiently large, then
$\delta$ sufficiently small, with $\kappa$ as above. This gives
$\mathbb E S=\Omega(pN/t)=\Omega(L/d^3)$.

\paragraph{Converting the score to information.}
Write $C=(J,D,X_P,X_V)$ and $Z'=Z_{I(J)}$. The statistic $S$ is a
function of $(C,Z',X_U)$. Let $\mu$ be their true joint law and
$\nu$ the law keeping $C$ and drawing $Z'$ and $X_U$ independently
from their respective conditional marginals given $C$. On $G$,
conditional on $C,Z'$ under $\nu$, the bits of $X_U$ are independent
and fair. Distinct retained trees have disjoint light coordinates.
Thus \eqref{eq:share-score} multiplies across trees, and off $G$
we have $S=0$. Consequently $\mathbb E_\nu e^S\le 1$.
The finite change-of-measure inequality of Donsker and Varadhan
\cite[Section 5.1]{duchi} here follows directly from Jensen's inequality, which yields
\[
 \mathbb E_\mu S-\mathbb E_\mu\ln(\mu/\nu)
 \le\ln\mathbb E_\nu e^S\le 0 .
\]
The second expectation on the left is $(\ln 2)I(Z'\,;X_U\mid C)$
by the conditional product definition of $\nu$. This proves
\eqref{eq:share-info}. Finally
$I(Z'\,;X_U\mid C)\le H(Z'\mid J,D,X_P)\le H(Z\mid D,X_P)$
by independence of $J$ and the full transcript.
\end{proof}

\begin{corollary}[Advice]\label{cor:share-advice}
Under the hypotheses of Theorem~\ref{thm:info}, let $A$ be any
discrete advice jointly distributed with $(D,X,Z)$, with the joint
draw independent of $J$. Then
\[
 H(A\mid D,X_P)+
 \sum_{g\in\mathcal R}\min\{1,p(f_g+1)\}H(Z_g\mid A,D,X_P)
 \ge bL/d^3 .
\]
In particular, if $H(A\mid D,X_P)<bL/d^3$, every deterministic
predictor based on $(A,D,X_P)$ with $\mathbb E E\le\delta N/d$
has $\mathbb E F>\delta N/d^2$.
\end{corollary}
\begin{proof}
Bound the information in \eqref{eq:share-info} by
$H(Z_{I(J)}\mid J,D,X_P)$ and adjoin $A$. The chain rule bounds
this entropy by
\[
 H(A\mid D,X_P)+H(Z_{I(J)}\mid A,J,D,X_P).
\]
For each fixed $J$ apply subadditivity to the second term. Independence
of $J$ gives coefficient $\Pr(g\in I(J))$ on each conditional marginal
entropy after averaging. Apply the inclusion bound. For a deterministic
predictor all these marginal entropies vanish, including the uncertainty
about the choice of erasures, proving the last assertion.
\end{proof}

\section*{AI assistance}
AI tools contributed to proof development, literature searches and drafting.
Separate AI agents reviewed the mathematical arguments. These reviews are
informal and do not constitute external peer review or a formal verification
of the theorems.

\end{document}